\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{xcolor,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,urlcolor=blue!55!black,
 citecolor=blue!45!black,
 pdftitle={Failure of simultaneous coverage for Witkovsk\'y's generalized Scheff\'e pairwise intervals},
 pdfsubject={Simultaneous inference for independent normal means with unknown variances}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title{Failure of simultaneous coverage for Witkovsk\'y's
generalized Scheff\'e pairwise intervals}
\author{\small Contributed by \href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{9 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Witkovsk\'y proposed generalized Scheff\'e intervals for all pairwise differences
of independent normal means with unknown, possibly unequal variances.
With two observations per group and any fixed nominal confidence level,
we show that simultaneous coverage tends to zero as the number of groups
increases, uniformly over all means and positive variances.
At nominal 95\% confidence, an exact rational calculation bounds coverage
below 92.671\% for 256 groups. The same bound holds conditional on the order
of the two observations in the first group, an observable event of probability
one half at every parameter value.
\end{abstract}

\section{The proposed intervals}

Let the $k\ge2$ groups be independent, with independent observations
$X_{i\ell}\sim N(\mu_i,\sigma_i^2)$ in group $i$.
Write $\bar X_i,S_i^2$ for its sample mean and unbiased sample variance,
$n_i$ for its size, $\nu_i=n_i-1$, and $a_i=S_i/\sqrt{n_i}$.
Witkovsk\'y \cite[eqs.~(35), (40)--(41)]{Witkovsky} gives an interval for each
$\mu_i-\mu_j$, centered at $\bar X_i-\bar X_j$. Writing $\kappa=k-1$ and
$q_u$ for a quantile of order $u$, its half-width is
\begin{equation}\label{eq:general}
 d_{ij}=q_{1-\alpha}\!\left(C_\kappa
    \sqrt{a_i^2/R_i^2+a_j^2/R_j^2}\right).
\end{equation}
In this quantile the observed $a_i,a_j$ are held fixed.
The auxiliary variables $C_\kappa^2\sim\chi^2_\kappa$ and
$\nu_\ell R_\ell^2\sim\chi^2_{\nu_\ell}$ for $\ell=i,j$ are independent.
Witkovsk\'y tabulates the critical values for up to six groups and asks in his
concluding discussion whether the joint region covers with at least its
nominal probability and whether it is free of negatively biased relevant
selections \cite[\S9]{Witkovsky}. Write $E$ for the event that
\emph{every} pairwise interval covers its own mean difference. We give a
uniform upper bound for $\Pr(E)$ that rules out both properties.

Dalal \cite{Dalal} obtained exact simultaneous confidence coefficients for all
linear combinations of heteroscedastic normal means using a maximum-modulus
construction. For the related omnibus test of equal means, simulations by
Krishnamoorthy, Lu and Mathew \cite[\S\S2.3, 3]{KLM} found excess rejection
by the generalized $F$ procedure. The larger pairwise region
in \eqref{eq:general} requires its own coverage analysis.

Take $n_i=2$ in every group. The pairwise half-width then has the simple form
\begin{equation}\label{eq:radius}
 d_{ij}=c(a_i+a_j),\qquad
 c=q_{1-\alpha}(C_\kappa/|G|),\quad G\sim N(0,1),\quad G\perp C_\kappa .
\end{equation}
This also follows from Witkovsk\'y's finite mixture formula
\cite[eqs.~(48)--(52)]{Witkovsky}. At $\nu_i=\nu_j=1$ it has one component,
and $c^2=\kappa\,q_{1-\alpha}(F_{\kappa,1})$. For a direct proof,
take independent standard normals $G_i,G_j,G$. For $a,b\ge0$,
\[
 a^2/G_i^2+b^2/G_j^2\ \stackrel{d}{=}\ (a+b)^2/G^2 .
\]
To see this, put $J(u)=\int_0^\infty\exp[-(x^2+u^2/x^2)/2]\,dx$.
Differentiation for $u>0$ followed by $y=u/x$ gives $J'(u)=-J(u)$,
and $J(0)=\sqrt{\pi/2}$ by continuity. Thus
$\mathbb E e^{-t/G^2}=e^{-\sqrt{2t}}$. Multiplication of the two
Laplace transforms gives the identity and hence \eqref{eq:radius}.

\section{A uniform bound on joint coverage}

The failure mechanism involves just two groups. If the mean in one group rises
above its true value by more than $ca_i$ and the mean in another falls below
its true value by more than $ca_j$, the interval for that pair misses.
The probability of either kind of error in a given group is independent
of its mean and variance.

\begin{theorem}\label{thm:uniform}
Fix $0<\alpha<1$ and let $p=\pi^{-1}\arctan(1/c)$ for the critical value
in \eqref{eq:radius}. With two observations per group,
\begin{equation}\label{eq:uniform}
 \sup_{\mu\in\mathbb R^k,\,\sigma\in(0,\infty)^k}\Pr_{\mu,\sigma}(E)
 \ \le\ 2(1-p)^k-(1-2p)^k\ \le\ 2e^{-kp}.
\end{equation}
In particular, the supremum tends to zero as $k\to\infty$.
\end{theorem}

\begin{proof}
Set $\tau_i=\sigma_i/\sqrt{2}$ and $e_i=\bar X_i-\mu_i$. Under normal
sampling $(e_i,a_i)=(\tau_i Z_i,\tau_i|G_i|)$ in law, with all $Z_i,G_i$
independent standard normals. Pairwise coverage is equivalent to
$|e_i-e_j|\le c(a_i+a_j)$ for all $i<j$. The events $e_i>ca_i$ and
$e_i<-ca_i$ each have probability $p$ by rotational symmetry of $(Z_i,G_i)$.
They are disjoint within a group and the groups are independent. If both
types occur, some pair misses. Inclusion--exclusion gives the probability
that at least one of the two types is absent as $2(1-p)^k-(1-2p)^k$.
The last inequality in \eqref{eq:uniform} uses $1-p\le e^{-p}$.

It remains to account for the dependence of $p$ on $k$. With $\Phi$ the
standard normal distribution function, \eqref{eq:radius} gives
\[
 \alpha=\mathbb E[2\Phi(C_\kappa/c)-1]
 \le \sqrt{2/\pi}\,\mathbb E C_\kappa/c
 \le \sqrt{2\kappa/\pi}/c .
\]
Consequently $kp\ge(k/\pi)\arctan(\alpha\sqrt{\pi/(2(k-1))})\to\infty$.
\end{proof}

\section{A finite counterexample and an observable selection}

\begin{proposition}\label{prop:finite}
At nominal confidence $19/20$, with $k=256$ independent groups of size two,
the supremum of simultaneous coverage over all means and positive variances
is less than $93/100$.
\end{proposition}
\begin{proof}
The bound on $c$ above and $25/8<\pi<22/7$ give
$c\le20\sqrt{510/\pi}<16\sqrt{255}<256$.
Since $\arctan x>x/(1+x^2)$ for $x>0$,
\[
 p>\frac{\arctan(1/256)}{\pi}>\frac{7}{22\cdot257}>\frac1{810}.
\]
For $k>1$ the derivative of $2(1-p)^k-(1-2p)^k$ is
$2k[(1-2p)^{k-1}-(1-p)^{k-1}]<0$ on $(0,1/2)$.
Substitution of $1/810$ in \eqref{eq:uniform} therefore bounds coverage by
\[
 B=2(809/810)^{256}-(808/810)^{256}<93/100 .
\]
For the sharper decimal bound stated in the abstract, the exact integer
comparison is
\[
 100000(2\cdot809^{256}-808^{256}) < 92671\cdot810^{256}.
\]
Eight successive squarings produce each power. Thus $B<0.92671<0.93$.
Its decimal expansion starts $0.926702316531\ldots$.
\end{proof}

A negatively biased relevant selection in the following sense is an
observable event $A$, of positive probability at every parameter value,
on which coverage falls below nominal by a fixed positive margin
uniformly in the parameters \cite[\S\S2.1, 2.3]{MullerNorets}.

\begin{corollary}\label{cor:selection}
In Proposition~\ref{prop:finite}, let $A=\{X_{11}>X_{12}\}$.
For every $\mu,\sigma$,
$\Pr_{\mu,\sigma}(A)=1/2$ and $\Pr_{\mu,\sigma}(E\mid A)<93/100$.
\end{corollary}
\begin{proof}
The within-group difference $X_{11}-X_{12}$ is centered normal and
independent of the first group's mean. Its sign is fair and independent
of its absolute value, which determines $S_1$. Independence across
groups now makes $A$ independent of all sample means and variances.
For each fixed parameter these statistics determine $E$, so the
conditional probability equals the unconditional one.
\end{proof}

The selection inherits the unconditional shortfall. A bettor who participates
only on $A$, receives $1$ on a miss and pays $\alpha/(1-\alpha)$ on
coverage has expected net gain
$\Pr(A)[1-\alpha-\Pr(E\mid A)]/(1-\alpha)>1/95$.
The same coverage bounds apply to the generalized region in
\cite[eq.~(30)]{Witkovsky}. For each proposed vector of contrasts, the
omnibus $p$-value is at most the minimum of the pairwise $p$-values
\cite[eqs.~(32), (38)]{Witkovsky}. Acceptance by the omnibus region
therefore implies acceptance by every pairwise interval.
The counterexample concerns joint coverage. Robinson's result on
negatively biased relevant selections concerns Fisher's original interval
for two means \cite{Robinson}.

\paragraph{Provenance.} This is a primarily AI-generated research note.
OpenAI Codex assisted with the proof audit, citation checks and preparation
of this version.

\end{document}